\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm,top=28mm,bottom=29mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,enumitem}

\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Growth constants for Collatz iteration},pdfauthor={A. M. Silva}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\setlist{itemsep=2pt,topsep=5pt,leftmargin=*}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Ent}{\mathcal H}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\crit}{\alpha_*}

\title{Growth constants for Collatz iteration}
\author{A. M. Silva}
\date{}

\makeatletter
\renewcommand{\@maketitle}{%
  \begingroup
    \centering
    \setlength{\parskip}{0pt}%
    {\LARGE\@title\par}
    \ifx\@author\@empty\else
      \vspace{12pt}%
      {\normalfont\large\@author\par}
    \fi
  \endgroup
  \vspace{17pt}%
}
\makeatother
\renewenvironment{abstract}{%
  \par\small
  {\centering\bfseries\abstractname\par}
  \vspace{5pt}%
  \setlength{\leftskip}{2.5em}%
  \setlength{\rightskip}{2.5em}%
  \hyphenpenalty=2500
  \exhyphenpenalty=500
  \tolerance=1400
  \noindent\ignorespaces
}{\par\medskip}

\begin{document}
\maketitle

\begin{abstract}
There are \(2^k\) possible parity sequences in the first \(k\)
iterations of the Collatz map. How many distinct arithmetic
transformations do they determine? We answer this question to
exponential order by counting the distinct affine functions obtained
when the first \(k\) binary digits of the initial value are fixed.
Let \(N_k\) denote the number of such functions. The \(\binom{k}{h}\) parity sequences
with \(h\) odd steps all give slope \(3^h\), and the constant term
can take at most \(3^h\) values. We prove that whenever \(h/k\) has a
limit, the smaller of these two bounds gives the exact exponential
rate for the number of distinct functions of that slope. The rate
is largest at the proportion \(\crit=0.609089\ldots\) of odd steps
for which the two bounds agree to exponential order. It follows
that \(N_k^{1/k}\to\rho=3^{\crit}=1.9525837664\ldots\).
Among the positive odd multipliers \(a\) in the \(an+1\) family,
\(3\) is the only one with growth constant strictly between \(1\)
and \(2\). For \(a=1\) there are two functions for every \(k\ge1\),
while for each odd \(a\ge5\) the number of distinct functions
divided by \(2^k\) tends to a positive limit.
\end{abstract}

\noindent\textbf{Keywords.} Collatz map, parity words, affine maps,
growth rates, regular languages.

\section{Introduction}\label{sec:intro}

The Collatz conjecture asks whether every positive integer eventually
reaches \(1\) under iteration of the map
\[
 T(n)=
 \begin{cases}
 n/2 & \text{if \(n\) is even},\\
 (3n+1)/2 & \text{if \(n\) is odd}.
 \end{cases}
\]
When \(n\) is odd, \(3n+1\) is even, so the odd rule includes the
next division by two. With this convention the \(k\) lowest binary
digits of the starting value determine the parities of
\(n,T(n),\ldots,T^{k-1}(n)\), and these parities in turn determine
the \(k\) digits. This correspondence
is the finite form of the conjugacy studied by Bernstein and
Lagarias~\cite{bernstein}.

Prescribing a sequence of \(k\) parities therefore fixes the
remainder \(r\) in \(n=2^kz+r\), with \(0\le r<2^k\), and leaves
the quotient \(z\) arbitrary. If \(h\) of the inputs are odd, the
\(k\) divisions by two cancel the factor \(2^k\) multiplying \(z\)
and each odd step contributes a factor of \(3\). Thus
\[
 T^k(2^kz+r)=3^h z+T^k(r).
\]
Moving an odd step to a different position changes \(r\) but can
leave \(T^k(r)\) unchanged. The two sequences then give the same
result for every \(z\).

For fixed \(h\), counting distinct maps amounts to counting the
values of \(T^k(r)\) among the \(\binom{k}{h}\) corresponding
remainders. We study how the total number of maps grows with \(k\)
for different multipliers in the odd step.

For positive odd integers \(a,b\), let \(T=T_{a,b}\) act on the
nonnegative integers by
\[
 T(2z)=z,\qquad T(2z+1)=az+\frac{a+b}{2}.
\]
The classical map corresponds to \(a=3\) and \(b=1\). We take all
\(k\) steps even if an earlier iterate equals \(1\). Let \(h_r\)
be the number of odd terms among \(r,T(r),\ldots,T^{k-1}(r)\)
and put \(C_r=T^k(r)\). By Lemma~\ref{lem:words} the same
calculation gives
\begin{equation}\label{eq:N}
 T^k(2^kz+r)=a^{h_r}z+C_r,\qquad
 N_k(a,b)=\bigl|\{(a^{h_r},C_r):0\le r<2^k\}\bigr|,
\end{equation}
where \(N_k(a,b)\) counts the distinct affine maps. For \(a>1\)
this is also the number of pairs \((h_r,C_r)\). For \(a=1\)
every slope equals one, so only the constant terms distinguish
the maps.

\begin{theorem}\label{thm:main}
Let \(H(x)=-x\log x-(1-x)\log(1-x)\), with natural logarithms
and \(0\log0=0\). Let \(\crit\) be the unique solution of
\(H(x)=x\log3\) in \((1/2,1)\) and put \(\rho=3^{\crit}\).
Then \(N_k(1,1)=2\) for \(k\ge1\). As \(k\to\infty\),
\begin{equation}\label{eq:main}
 N_k(3,1)=\rho^{\,k+o(k)},\qquad
 N_k(a,1)\sim\kappa_a 2^k\quad(a\ge5\text{ odd}),
 \qquad 0<\kappa_a<1.
\end{equation}
For every fixed positive odd \(b\), the limit of \(N_k(a,b)^{1/k}\)
is the same as for \(b=1\).
\end{theorem}

Among the \(2^k\) parity words most have close to \(k/2\) odd steps.
For \(b=1\), the constant term of a word with \(h\) odd steps lies
between \(0\) and \(a^h-1\). At \(h\) near \(k/2\) this gives about
\((\sqrt a)^k\) choices to exponential order. For \(a=3\) there
are too few choices to distinguish most of these words. The largest
contribution to the count comes from words with a larger proportion
of odd steps, near \(0.60909\). For \(a\ge5\) the inequality
\(\sqrt a>2\) leaves room for a positive fraction of all words to
give distinct maps. Proving that this fraction stays positive
requires a bound on how many words can share a constant term.

\subsection{Earlier work}

For the classical map, Fourier Wren~\cite[\S10.5]{wren} counts
the pairs in \eqref{eq:N} and obtains the upper bound
\(\sum_{h=0}^k\min\{\binom{k}{h},3^h\}\). The same count occurs
as the sequence \(A(k)\) of Said Duran~\cite{duran}, who gives a
recurrence for the sets of constant terms, counts the intersections
of its two branches and tabulates the first 21 values.

The matching lower bound for the exponential rate can be deduced
from the proof of equation~(22) in Functor Vector~\cite[\S6]{vector}.
For \(1/2<x<\log_3 2\), that argument uses Leen's dimension
theorem~\cite[Theorem C]{leen} to obtain at least
\(\exp(k\min\{H(x),x\log3\}-o(k))\) distinct residues with
\(h=\lfloor xk-2k^{2/3}\rfloor\). Taking \(x=\crit\) and combining
the two bounds gives the classical growth constant in
Theorem~\ref{thm:main}.

The proof in Section~\ref{sec:growth} treats every sequence
\(h/k\to x\) and every odd prime power \(a\). It uses blocks of
equal length with the same number of odd steps. This fixes the
multiplier of each block and reduces the lower bound to a count of
residues of finite sums. Section~\ref{sec:classification} gives the
positive proportion for all odd \(a\ge5\), including those with
several distinct prime factors. Section~\ref{sec:collisions}
constructs representatives and relates their minimum lengths to the
generating function of the counts.

\section{Parity words and the coefficients of an iterate}\label{sec:affine}

A parity word \(w=w_0\cdots w_{k-1}\) records the inputs to the
successive steps, with \(w_i=1\) if \(T^i(n)\) is odd and \(w_i=0\)
otherwise. Write \(|w|=k\) for its length and \(h(w)=h\) for the
number of ones. If their positions are \(i_1<\cdots<i_h\), starting
at zero, put
\begin{equation}\label{eq:B}
 B_w=\sum_{j=1}^h 2^{i_j}a^{h-j}.
\end{equation}
For an input with word \(w\),
\begin{equation}\label{eq:iterate}
 2^k T^k(n)=a^h n+bB_w .
\end{equation}
Indeed, appending a zero leaves the right hand side unchanged.
Appending a one multiplies it by \(a\) and adds \(2^kb\).
In particular, if \(u\) is followed by \(v\), then
\begin{equation}\label{eq:concat}
 B_{uv}=a^{h(v)}B_u+2^{|u|}B_v .
\end{equation}

\begin{lemma}\label{lem:words}
Each word \(w\) of length \(k\) occurs on exactly one residue class
\(r\bmod 2^k\). On this class \eqref{eq:N} holds, with
\(2^kC_r=a^hr+bB_w\). For fixed \(k,h\) the integer \(B_w\)
determines \(w\).
\end{lemma}
\begin{proof}
At \(k=0\) the empty word occurs on all inputs. Suppose the
assertion holds at \(k\). The two classes modulo \(2^{k+1}\)
above \(r\) have representatives \(r\) and \(r+2^k\).
After \(k\) steps the corresponding values are \(C_r\) and
\(C_r+a^h\). Since \(a^h\) is odd, one class supplies the extension
by zero and the other the extension by one. Formula~\eqref{eq:iterate}
on the new classes gives \eqref{eq:N} at \(k+1\).

Finally \(a^hr\equiv-bB_w\pmod{2^k}\) determines \(r\), since
\(a^h\) is invertible modulo \(2^k\). The representative \(r\)
in turn determines each parity.
\end{proof}

\begin{example}\label{ex:three}
For the classical map, consider the three residue classes
\(1,4,5\bmod 8\). Their representatives all reach \(2\) after
three steps. On the full classes the calculations give
\[
\begin{array}{r@{\ \longmapsto\ }r@{\ \longmapsto\ }r@{\ \longmapsto\ }r}
8z+1&12z+2&6z+1&9z+2,\\
8z+4& 4z+2&2z+1&3z+2,\\
8z+5&12z+8&6z+4&3z+2.
\end{array}
\]
The first row has two odd steps and agrees with the other rows
only at \(z=0\). The last two rows have parity words \(001\)
and \(100\), respectively, and agree for every \(z\) after the
third step. In the formula for \(2^3C_r\) the change from
\(B_{001}=4\) to \(B_{100}=1\) exactly offsets the change in
\(3r\), since
\[
 3\cdot4+4=3\cdot5+1=16.
\]
This is the only pair of classes giving the same map, so
\(N_3(3,1)=7\) \cite[\S1]{duran}.
\end{example}

There is a direct recurrence for the maps. Write \([A,C]\) for
\(z\mapsto Az+C\). On specifying the next binary digit \(e\) of
the input, the variable \(z\) is replaced by \(2z+e\).
The input to the next step is then \(2Az+x\), where \(x=Ae+C\).
Consequently the two extensions of a map are given by
\begin{equation}\label{eq:update}
 [A,C]\longmapsto
 \begin{cases}
 [A,x/2] & \text{if \(x\) is even},\\
 [aA,(ax+b)/2] & \text{if \(x\) is odd}.
 \end{cases}
\end{equation}
The parity used in the update is that of \(x\), which can differ
from \(e\). Equal maps have the same two extensions. In particular
\(N_{k+1}(a,b)\le2N_k(a,b)\), so \(N_k(a,b)/2^k\) is nonincreasing.

\section{Products and binary sections}\label{sec:monoid}

Writing the input as \(2z+e\) leaves either the identity or the
map \(g(z)=az+(a+b)/2\) after one step. To see which maps can
act on the remaining digits, first allow composition and the
removal of low digits as separate operations.

\begin{definition}
For \(0\le u<2^\ell\), the section of \(F\) at the binary word
of width \(\ell\) and value \(u\) is the map
\[
 F|_u(z)=\left\lfloor F(2^\ell z+u)/2^\ell\right\rfloor.
\]
The width includes any leading zeroes. The residual monoid is the
smallest monoid containing \(g\) and closed under these sections.
\end{definition}

The formulas for composition, with the rightmost map applied
first, and for sections are
\[
 [A,d][B,e]=[AB,d+Ae],\qquad
 [A,d]|_u=\left[A,\left\lfloor\frac{Au+d}{2^\ell}\right\rfloor\right].
\]
For example the two sections of \(3z+2\) at width one are \(3z+1\)
and \(3z+2\). Taking the section of \(3z+1\) at zero gives \(3z\),
so all three possible constant terms occur.

\begin{proposition}\label{prop:free}
For \(1\le b<a\) the residual monoid is free on the \(a\) maps
\(x_d=[a,d]\), \(0\le d<a\). Its products of length \(h\)
are precisely the maps \([a^h,d]\) with \(0\le d<a^h\).
\end{proposition}
\begin{proof}
Put \(c=(a+b)/2<a\) and choose \(2^\ell>a\).
As \(u\) runs from \(0\) to \(2^\ell-1\), the integers
\(\lfloor(au+c)/2^\ell\rfloor\) start at \(0\), end at \(a-1\)
and increase by at most one at a time. Thus each \(x_d\) occurs.
Every section of an \(x_d\) is again one of these maps. The same
closure holds for their products since
\[
 (FG)|_u=F|_{G(u)\bmod 2^\ell}\,G|_u
\]
with width \(\ell\) on both sides. Now
\[
 x_{d_0}x_{d_1}\cdots x_{d_{h-1}}
   =[a^h,d_0+ad_1+\cdots+a^{h-1}d_{h-1}].
\]
The slope determines the length. The base \(a\) expansion of the
constant term to that length determines the factors.
\end{proof}

These generators occur in the binary automaton of Bartholdi and
\v{S}uni\'c~\cite[Proposition 3]{bartholdi}. If \(b\ge a>1\),
the same calculation with \(2^\ell>\max(a,c)\) also gives \(x_a\),
and \(x_a x_0=x_0 x_1\). For \(a=b=1\) the residual monoid
consists of the nonnegative integer translations.

In the arithmetic recurrence \eqref{eq:update}, taking a section
leaves the product length unchanged. Multiplication on the left
by \(g\) then occurs exactly when \(x\) is odd. Hence \(h\) odd
steps give a product of length \(h\) and, when \(b<a\),
\begin{equation}\label{eq:range}
                  0\le C_r<a^h .
\end{equation}
For \(a=3\) and \(b=1\) there are \(1+3+\cdots+3^{10}=88\,573\)
formal products of length at most ten. Only \(438\) occur after
ten steps. Even when all ten steps are odd, there is only one
parity word to supply a product of length ten.

\section{Counting maps with the same slope}\label{sec:growth}

For the rest of this section suppose \(a>1\). Fix the length \(k\)
and the number \(h\) of odd steps. Reduction of \eqref{eq:iterate}
modulo \(a^h\) gives
\begin{equation}\label{eq:residue}
 C_r\equiv b\,2^{-k}B_w\pmod{a^h}.
\end{equation}
Since \(a\) is odd, the powers of two in this congruence are
invertible. When \(b=1\), the range \eqref{eq:range} makes
\(C_r\) the unique representative of its residue in
\(\{0,\ldots,a^h-1\}\). It therefore suffices to count the residues
\[
 M_{k,h}(a)=\bigl|\{B_w\bmod a^h:|w|=k,\ h(w)=h\}\bigr|,
 \qquad M_{k,0}(a)=1.
\]
Different values of \(h\) give different slopes. Counting the words
and then the available residues gives
\begin{equation}\label{eq:layer}
 N_k(a,1)=\sum_{h=0}^k M_{k,h}(a),\qquad
 M_{k,h}(a)\le\min\left\{\binom kh,a^h\right\}.
\end{equation}

For general \(b\), multiplication by \(b\) identifies at most
\(\gcd(b,a^h)\le b\) residues. A single residue may now give
several constant terms. By \eqref{eq:B},
\(B_w/a^h=\sum_{j=1}^h 2^{i_j}/a^j<2^k\). Substitution in
\eqref{eq:iterate} gives \(0\le C_r<(1+b)a^h\), so there are at
most \(1+b\) choices above any one residue. Thus
\begin{equation}\label{eq:offset}
 b^{-1}N_k(a,1)\le N_k(a,b)\le(1+b)N_k(a,1).
\end{equation}

\subsection{Concatenation and the existence of the growth rate}

Choose one word for each residue counted by \(M_{k,h}(a)\) and
one for each residue counted by \(M_{\ell,j}(a)\). For two such
words \(u,v\), the residue of \(B_{uv}\) modulo \(a^{h+j}\)
determines both choices. Indeed, reducing first modulo \(a^j\)
gives \(2^kB_v\) by \eqref{eq:concat}. This determines the
chosen \(v\) and hence the integer \(B_v\). Subtracting
\(2^kB_v\) and dividing by \(a^j\) recovers \(B_u\bmod a^h\).
The use of a single representative for each residue allows the
subtraction at the full precision \(a^{h+j}\). It follows that
\begin{equation}\label{eq:super}
 M_{k+\ell,h+j}(a)\ge M_{k,h}(a)M_{\ell,j}(a).
\end{equation}
In particular \(m_k=\max_h M_{k,h}(a)\) satisfies
\(m_{k+\ell}\ge m_km_\ell\). Since
\(m_k\le N_k(a,1)\le(k+1)m_k\), Fekete's lemma applied to
\(\log m_k\) and \eqref{eq:offset} give
\begin{equation}\label{eq:sup}
 \lim_{k\to\infty}N_k(a,b)^{1/k}=\sup_{k\ge1}m_k^{1/k}.
\end{equation}

\subsection{The proportion of odd steps}

For \(h/k\) near \(x\), the two bounds in \eqref{eq:layer} have
logarithms close to \(kH(x)\) and \(kx\log a\). The next result
shows that, for a prime power, identifying words with the same
residue causes no further loss in the exponential rate.

\begin{theorem}\label{thm:profile}
Let \(a\) be an odd prime power. For every sequence of integers
\(0\le h_k\le k\) with \(h_k/k\to x\),
\begin{equation}\label{eq:profile}
 \lim_{k\to\infty}\frac{\log M_{k,h_k}(a)}{k}
       =\min\{H(x),x\log a\}.
\end{equation}
\end{theorem}
\begin{proof}
The upper bound follows from \eqref{eq:layer} and Stirling's
formula. This also proves the assertion at \(x=0,1\), since
\(M_{k,h_k}(a)\ge1\). Suppose \(0<x<1\).

First restrict the words to a concatenation of \(n\) blocks,
each of length \(m\) with \(j\) ones, where \(0<j<m\). Set
\[
 q=a^j,\qquad s=2^m,\qquad D=\{B_w:|w|=m,\ h(w)=j\}.
\]
There are \(\binom mj\) different integers in \(D\) by
Lemma~\ref{lem:words}. Number the blocks from right to left.
For two blocks one has \(B_{w_2w_1}=sB_{w_1}+qB_{w_2}\),
and repeated application of \eqref{eq:concat} gives
\begin{equation}\label{eq:block}
 B_{w_n\cdots w_1}=s^{n-1}\sum_{i=1}^n(q/s)^{i-1}B_{w_i}.
\end{equation}
Distinct block sequences give distinct sums as rational numbers
because they give distinct integers on the left. The question is
how many remain distinct modulo \(q^n\).

Lemma~\ref{lem:separation} in Appendix~\ref{app:block} applies
since \(q\) is a prime power and \(s\) is coprime to \(q\).
Multiplication by \(s^{n-1}\) permutes the residues. Hence for
fixed \(m,j\) the restricted words alone give
\[
 \log M_{nm,nj}(a)\ge
 n\min\left\{\log\binom mj,j\log a\right\}+o(n).
\]

For a general length \(k\), fit as many such blocks as the
prescribed numbers of ones and zeroes allow. Their number is
\[
 n=\min\left\{\left\lfloor\frac{h_k}{j}\right\rfloor,
                 \left\lfloor\frac{k-h_k}{m-j}\right\rfloor\right\}.
\]
Appending the remaining bits in a fixed order preserves all the
distinctions by \eqref{eq:super}. Dividing by \(k\) and letting
\(k\to\infty\) gives
\[
 \liminf_{k\to\infty}\frac{\log M_{k,h_k}(a)}k
 \ge\min\left\{\frac{x}{j/m},\frac{1-x}{1-j/m}\right\}
 \min\left\{\frac1m\log\binom mj,\frac jm\log a\right\}.
\]
Now let \(m\to\infty\) with \(j/m\to x\). The first factor tends
to one and Stirling's formula gives \eqref{eq:profile}.
\end{proof}

\section{The growth constant for each multiplier}\label{sec:classification}

\subsection{The classical map}

For \(a=3\), \(H(1/2)=\log2>\frac12\log3\), while \(H(1)=0\).
Since \(H\) decreases strictly on \([1/2,1]\), it meets the line
\(x\log3\) exactly once in this interval. Write \(\crit\) for the value of \(x\)
at the intersection. By concavity, \(H(x)>x\log3\) for
\(0<x<\crit\). Thus the smaller of the two functions increases
up to \(\crit\) and decreases thereafter. Exponentiating
\eqref{eq:profile} gives the growth factor \(G_a(x)\) plotted in
Figure~\ref{fig:rates} for \(a=3\) and \(a=5\).

\begin{figure}[htbp]
\centering
\begingroup
\tikzset{
   classical/.style={black,line width=1.05pt,line join=round},
   five/.style={black!75,line width=.85pt,dash pattern=on 3pt off 1.7pt},
   guide/.style={black!55,densely dotted,line width=.55pt},
   gridline/.style={black!18,line width=.35pt}}
\begin{tikzpicture}[x=6.05cm,y=3.68cm,font=\footnotesize]
  \node[above] at (.5,2.083) {\textbf{Growth factor \(G_a(x)\)}};
  \foreach \y/\v in {1/1,1.25/1.25,1.5/1.50,1.75/1.75,2/2} {
    \draw[gridline] (0,\y) -- (1,\y);
    \draw (0,\y) -- ++(-2pt,0) node[left,inner sep=2pt] {\(\v\)};
  }
  \draw (0,2.075) -- (0,1) -- (1,1);
  \foreach \x/\v in {0/0,.25/0.25,.5/0.50,.6090898/\crit,.75/0.75,1/1}
    \draw (\x,1) -- ++(0,-2pt) node[below,inner sep=2.5pt] {\(\v\)};
  \node[below] at (.5,.838) {Proportion of odd steps \(x\)};
  \draw[guide] (.6090898,1) -- (.6090898,1.9525838);
  \draw[five] plot coordinates {
    (0.0000000,1.0000000) (0.0124514,1.0202418) (0.0249027,1.0408934) (0.0373541,1.0619629)
    (0.0498054,1.0834590) (0.0622568,1.1053902) (0.0747081,1.1277653) (0.0871595,1.1505933)
    (0.0996108,1.1738834) (0.1120622,1.1976450) (0.1245135,1.2218875) (0.1369649,1.2466207)
    (0.1494162,1.2718546) (0.1618676,1.2975992) (0.1743189,1.3238650) (0.1867703,1.3506624)
    (0.1992216,1.3780023) (0.2116730,1.4058956) (0.2241243,1.4343534) (0.2365757,1.4633874)
    (0.2490270,1.4930090) (0.2614784,1.5232302) (0.2739297,1.5540632) (0.2863811,1.5855202)
    (0.2988324,1.6176140) (0.3112838,1.6503575) (0.3237351,1.6837637) (0.3361865,1.7178462)
    (0.3486378,1.7526185) (0.3610892,1.7880947) (0.3735405,1.8242890) (0.3859919,1.8612159)
    (0.3984432,1.8988903) (0.4108946,1.9373273) (0.4233459,1.9765423) (0.4297338,1.9802829)
    (0.4361216,1.9837003) (0.4425095,1.9867939) (0.4488973,1.9895631) (0.4552851,1.9920076)
    (0.4616730,1.9941270) (0.4680608,1.9959209) (0.4744486,1.9973891) (0.4808365,1.9985312)
    (0.4872243,1.9993472) (0.4936122,1.9998368) (0.5000000,2.0000000) (0.5072727,1.9997884)
    (0.5145453,1.9991538) (0.5218180,1.9980962) (0.5290906,1.9966159) (0.5363633,1.9947132)
    (0.5436359,1.9923885) (0.5509086,1.9896422) (0.5581812,1.9864750) (0.5654539,1.9828875)
    (0.5727265,1.9788805) (0.5799992,1.9744547) (0.5872718,1.9696112) (0.5945445,1.9643507)
    (0.6018171,1.9586746) (0.6090898,1.9525838)};
  \draw[classical] plot coordinates {
    (0.0000000,1.0000000) (0.0121818,1.0134730) (0.0243636,1.0271276) (0.0365454,1.0409661)
    (0.0487272,1.0549910) (0.0609090,1.0692050) (0.0730908,1.0836104) (0.0852726,1.0982099)
    (0.0974544,1.1130061) (0.1096362,1.1280017) (0.1218180,1.1431993) (0.1339997,1.1586016)
    (0.1461815,1.1742115) (0.1583633,1.1900317) (0.1705451,1.2060650) (0.1827269,1.2223143)
    (0.1949087,1.2387826) (0.2070905,1.2554727) (0.2192723,1.2723878) (0.2314541,1.2895307)
    (0.2436359,1.3069045) (0.2558177,1.3245125) (0.2679995,1.3423577) (0.2801813,1.3604433)
    (0.2923631,1.3787726) (0.3045449,1.3973488) (0.3167267,1.4161753) (0.3289085,1.4352555)
    (0.3410903,1.4545927) (0.3532721,1.4741905) (0.3654539,1.4940523) (0.3776357,1.5141817)
    (0.3898175,1.5345823) (0.4019992,1.5552578) (0.4141810,1.5762118) (0.4263628,1.5974482)
    (0.4385446,1.6189706) (0.4507264,1.6407830) (0.4629082,1.6628894) (0.4750900,1.6852935)
    (0.4872718,1.7079995) (0.4994536,1.7310114) (0.5116354,1.7543334) (0.5238172,1.7779696)
    (0.5359990,1.8019242) (0.5481808,1.8262015) (0.5603626,1.8508060) (0.5725444,1.8757420)
    (0.5847262,1.9010139) (0.5969080,1.9266263) (0.6090898,1.9525838) (0.6190843,1.9435392)
    (0.6289635,1.9338349) (0.6387272,1.9235010) (0.6483751,1.9125678) (0.6579067,1.9010649)
    (0.6673217,1.8890219) (0.6766197,1.8764679) (0.6858004,1.8634316) (0.6948634,1.8499413)
    (0.7038083,1.8360250) (0.7126348,1.8217100) (0.7213424,1.8070235) (0.7299306,1.7919919)
    (0.7383992,1.7766412) (0.7467477,1.7609969) (0.7549756,1.7450838) (0.7630825,1.7289264)
    (0.7710680,1.7125486) (0.7789315,1.6959737) (0.7866726,1.6792243) (0.7942909,1.6623226)
    (0.8017858,1.6452902) (0.8091568,1.6281482) (0.8164034,1.6109170) (0.8235250,1.5936165)
    (0.8305212,1.5762661) (0.8373913,1.5588845) (0.8441348,1.5414900) (0.8507510,1.5241002)
    (0.8572393,1.5067325) (0.8635992,1.4894035) (0.8698300,1.4721292) (0.8759309,1.4549256)
    (0.8819013,1.4378078) (0.8877405,1.4207905) (0.8934478,1.4038882) (0.8990223,1.3871149)
    (0.9044632,1.3704842) (0.9097699,1.3540092) (0.9149413,1.3377029) (0.9199766,1.3215780)
    (0.9248749,1.3056469) (0.9296352,1.2899217) (0.9342565,1.2744144) (0.9387378,1.2591369)
    (0.9430779,1.2441010) (0.9472757,1.2293184) (0.9513300,1.2148011) (0.9552395,1.2005609)
    (0.9590028,1.1866101) (0.9626185,1.1729610) (0.9660851,1.1596265) (0.9694009,1.1466201)
    (0.9725643,1.1339559) (0.9755733,1.1216488) (0.9784260,1.1097150) (0.9811201,1.0981721)
    (0.9836534,1.0870393) (0.9860232,1.0763380) (0.9882266,1.0660925) (0.9902605,1.0563305)
    (0.9921212,1.0470844) (0.9938045,1.0383925) (0.9953057,1.0303014) (0.9966190,1.0228694)
    (0.9977374,1.0161715) (0.9986519,1.0103096) (0.9993502,1.0054328) (0.9998134,1.0017904)
    (1.0000000,1.0000000)};
  \draw[fill=white,line width=.8pt] (.5,2) circle[radius=2pt];
  \fill (.6090898,1.9525838) circle[radius=2.15pt];
  \node at (.151,1.596) {\(a=5\)};
  \node at (.451,1.415) {\(a=3\)};
  \node at (.84,1.88) {\(e^{H(x)}\)};
\end{tikzpicture}
\hspace{3mm}
\begin{tikzpicture}[x=24.2cm,y=21.47cm,font=\footnotesize]
  \node[above] at (.575,2.0294) {\textbf{The two maxima}};
  \foreach \y/\v in {1.84/1.84,1.88/1.88,1.92/1.92,1.96/1.96,2/2} {
    \draw[gridline] (.45,\y) -- (.70,\y);
    \draw (.45,\y) -- ++(-2pt,0) node[left,inner sep=2pt] {\(\v\)};
  }
  \draw (.45,2.024) -- (.45,1.84) -- (.70,1.84);
  \foreach \x/\v in {.45/0.45,.50/0.50,.55/0.55,.6090898/\crit,.65/0.65,.70/0.70}
    \draw (\x,1.84) -- ++(0,-2pt) node[below,inner sep=2.5pt] {\(\v\)};
  \node[below] at (.575,1.8122) {Proportion of odd steps \(x\)};
  \draw[guide] (.5,1.84) -- (.5,2);
  \draw[guide] (.6090898,1.84) -- (.6090898,1.9525838);
  \draw[five] plot coordinates {
    (0.4500000,1.9900083) (0.4533333,1.9912952) (0.4566667,1.9924936) (0.4600000,1.9936034)
    (0.4633333,1.9946246) (0.4666667,1.9955572) (0.4700000,1.9964011) (0.4733333,1.9971562)
    (0.4766667,1.9978226) (0.4800000,1.9984002) (0.4833333,1.9988890) (0.4866667,1.9992889)
    (0.4900000,1.9996000) (0.4933333,1.9998222) (0.4966667,1.9999556) (0.5000000,2.0000000)
    (0.5034091,1.9999535) (0.5068181,1.9998141) (0.5102272,1.9995816) (0.5136362,1.9992563)
    (0.5170453,1.9988379) (0.5204543,1.9983267) (0.5238634,1.9977226) (0.5272724,1.9970256)
    (0.5306815,1.9962358) (0.5340906,1.9953531) (0.5374996,1.9943777) (0.5409087,1.9933097)
    (0.5443177,1.9921489) (0.5477268,1.9908955) (0.5511358,1.9895496) (0.5545449,1.9881112)
    (0.5579539,1.9865803) (0.5613630,1.9849572) (0.5647720,1.9832417) (0.5681811,1.9814340)
    (0.5715902,1.9795342) (0.5749992,1.9775424) (0.5784083,1.9754586) (0.5818173,1.9732830)
    (0.5852264,1.9710156) (0.5886354,1.9686565) (0.5920445,1.9662060) (0.5954535,1.9636639)
    (0.5988626,1.9610306) (0.6022717,1.9583060) (0.6056807,1.9554904) (0.6090898,1.9525838)};
  \draw[classical] plot coordinates {
    (0.5550325,1.8400000) (0.5580357,1.8460808) (0.5610389,1.8521817) (0.5640421,1.8583027)
    (0.5670453,1.8644440) (0.5700484,1.8706056) (0.5730516,1.8767875) (0.5760548,1.8829899)
    (0.5790580,1.8892128) (0.5820612,1.8954562) (0.5850643,1.9017202) (0.5880675,1.9080050)
    (0.5910707,1.9143105) (0.5940739,1.9206369) (0.5970771,1.9269842) (0.6000802,1.9333524)
    (0.6030834,1.9397417) (0.6060866,1.9461522) (0.6090898,1.9525838) (0.6123366,1.9497310)
    (0.6155834,1.9467960) (0.6188301,1.9437788) (0.6220769,1.9406796) (0.6253237,1.9374984)
    (0.6285705,1.9342354) (0.6318173,1.9308907) (0.6350641,1.9274644) (0.6383109,1.9239567)
    (0.6415577,1.9203677) (0.6448045,1.9166975) (0.6480513,1.9129463) (0.6512981,1.9091142)
    (0.6545449,1.9052013) (0.6577917,1.9012078) (0.6610385,1.8971339) (0.6642853,1.8929796)
    (0.6675321,1.8887451) (0.6707789,1.8844306) (0.6740256,1.8800362) (0.6772724,1.8755620)
    (0.6805192,1.8710082) (0.6837660,1.8663750) (0.6870128,1.8616626) (0.6902596,1.8568709)
    (0.6935064,1.8520003) (0.6967532,1.8470509) (0.7000000,1.8420228)};
  \draw[fill=white,line width=.8pt] (.5,2) circle[radius=2pt];
  \draw[black!65,line width=.45pt] (.45,1.9525838) -- (.6090898,1.9525838);
  \node[right,inner sep=1.5pt,fill=white] at (.459,1.939)
     {\(\rho=1.9525837664\ldots\)};
  \fill (.6090898,1.9525838) circle[radius=2.15pt];
  \node at (.500,2.013) {\(a=5\)};
  \draw[black!65,line width=.4pt] (.6124,1.9555) -- (.627,1.967);
  \node at (.644,1.9745) {\(a=3\)};
\end{tikzpicture}
\endgroup
\caption{The growth factor \(G_a(x)=\min\{a^x,e^{H(x)}\}\) for
maps with a limiting proportion \(x\) of odd steps. The solid
curve for \(a=3\) reaches
\(\rho=3^{\crit}\) at \(x=\crit\approx0.60909\). The dashed curve
for \(a=5\) reaches \(2\) at \(x=1/2\). The two curves coincide
for \(x\ge\crit\).}
\label{fig:rates}
\end{figure}

Taking \(h_k=\lfloor\crit k\rfloor\) in
Theorem~\ref{thm:profile} gives the lower bound
\(\log N_k(3,1)\ge k\crit\log3+o(k)\). For the upper bound,
\(\binom kh\le\exp(kH(h/k))\) gives
\(M_{k,h}(3)\le 3^{\crit k}\) for every \(h\), and there are only
\(k+1\) terms in \eqref{eq:layer}. Hence
\[
 \lim_{k\to\infty}N_k(3,1)^{1/k}=3^{\crit}=\rho .
\]
The rational estimates in Appendix~\ref{app:checks} give
\begin{equation}\label{eq:decimal}
 0.60908976792<\crit<0.60908976793,\qquad
 1.9525837664<\rho<1.9525837665 .
\end{equation}

Figure~\ref{fig:roots} shows how slowly the roots
\(N_k(3,1)^{1/k}\) approach \(\rho\). The first two equal \(2\).
They decrease to \(69^{1/7}\approx1.83102\) at \(k=7\) and then
increase through \(k=34\), where the count is \(2\,064\,836\,489\).
For larger \(k\) we estimate the overlap between the two sets
in the recurrence of Appendix~\ref{app:checks}. Appendix~\ref{app:overlap}
shows that the model has the same growth constant and gives
independent bounds for the actual count.

\begin{figure}[htbp]
\centering
\begingroup
\begin{tikzpicture}[x=2.54cm,y=20.6cm,font=\footnotesize]
  \foreach \y in {1.80,1.84,1.88,1.92,2.00}
    \draw[black!17,line width=.35pt] (-.055,\y) -- (5.055,\y);
  \draw[black!85] (-.055,2.012) -- (-.055,1.80) -- (5.055,1.80);
  \foreach \y in {1.80,1.84,1.88,1.92,1.96,2.00}
    \draw (-.055,\y) -- ++(-2.5pt,0) node[left,inner sep=2.5pt] {\(\y\)};
  \foreach \x/\v in {0/1,.4771213/3,1/10,1.5314789/34,2/100,3/{1\,000},4/{10\,000},5/{100\,000}}
    \draw (\x,1.80) -- ++(0,-2.5pt) node[below,inner sep=2.5pt] {\(\v\)};
  \node[rotate=90] at (-.51,1.905) {Growth per step};
  \node[below] at (2.5,1.769) {Number of steps \(k\) (logarithmic scale)};
  \draw[black!55,densely dotted,line width=.5pt] (1.5314789,1.8) -- (1.5314789,1.995);
  \draw[black!80,line width=.78pt,dash pattern=on 4pt off 2.5pt]
       (-.055,1.9525837664) -- (5.055,1.9525837664);
  \node[above,inner sep=3pt] at (2.9,1.9525837664) {\(\rho=1.9525837664\ldots\)};
  \draw[black,line width=.68pt,line join=round]
       plot[mark=*,mark size=1.01pt,mark options={line width=.13pt}] coordinates {
    (0.0000000,2.000000000) (0.3010300,2.000000000) (0.4771213,1.912931183)
    (0.6020600,1.861209718) (0.6989700,1.838416287) (0.7781513,1.833569035)
    (0.8450980,1.831018479) (0.9030900,1.832210911) (0.9542425,1.834222366)
    (1.0000000,1.837161819) (1.0413927,1.840110871) (1.0791812,1.842930814)
    (1.1139434,1.845618333) (1.1461280,1.848173925) (1.1760913,1.850508396)
    (1.2041200,1.852730066) (1.2304489,1.854821780) (1.2552725,1.856808794)
    (1.2787536,1.858697237) (1.3010300,1.860489014) (1.3222193,1.862202679)
    (1.3424227,1.863839975) (1.3617278,1.865409457) (1.3802112,1.866915369)
    (1.3979400,1.868357660) (1.4149733,1.869744368) (1.4313638,1.871079975)
    (1.4471580,1.872363481) (1.4623980,1.873602059) (1.4771213,1.874795846)
    (1.4913617,1.875946958) (1.5051500,1.877060185) (1.5185139,1.878135093)
    (1.5314789,1.879174997)
    };
  \draw[black!74,line width=.9pt,line join=round] plot coordinates {
    (1.5314789,1.879239981) (1.5440680,1.880258265) (1.5563025,1.881243942)
    (1.5682017,1.882198554) (1.5797836,1.883123551) (1.5910646,1.884020306)
    (1.6020600,1.884890113) (1.6127839,1.885734193) (1.6232493,1.886553697)
    (1.6334685,1.887349712) (1.6434527,1.888123265) (1.6532125,1.888875325)
    (1.6627578,1.889606806) (1.6720979,1.890318574) (1.6812412,1.891011447)
    (1.6901961,1.891686198) (1.6989700,1.892343559) (1.7242759,1.894218065)
    (1.7481880,1.895958974) (1.7781513,1.898097029) (1.7993405,1.899578915)
    (1.8061800,1.900051798) (1.8260748,1.901412031) (1.8512583,1.903100736)
    (1.8750613,1.904662319) (1.8976271,1.906111368) (1.9030900,1.906457541)
    (1.9242793,1.907783125) (1.9493900,1.909318620) (1.9731279,1.910734742)
    (1.9822712,1.911271014) (2.0000000,1.912296272) (2.0253059,1.913726494)
    (2.0492180,1.915042178) (2.0755470,1.916450876) (2.1003705,1.917740973)
    (2.1072100,1.918089977) (2.1238516,1.918927625) (2.1492191,1.920173219)
    (2.1760913,1.921451995) (2.1986571,1.922493948) (2.2253093,1.923687659)
    (2.2504200,1.924776334) (2.2741578,1.925773944) (2.3010300,1.926866973)
    (2.3242825,1.927782258) (2.3502480,1.928771579) (2.3747483,1.929674045)
    (2.3996737,1.930561942) (2.4082400,1.930860176) (2.4248816,1.931429609)
    (2.4502491,1.932272749) (2.4756712,1.933088244) (2.4996871,1.933832221)
    (2.5051500,1.933997940) (2.5250448,1.934590637) (2.5502284,1.935316989)
    (2.5751878,1.936011192) (2.5998831,1.936673573) (2.6253125,1.937330927)
    (2.6503075,1.937953315) (2.6748611,1.938542466) (2.6998377,1.939119817)
    (2.7092700,1.939332227) (2.7250945,1.939681811) (2.7497363,1.940209609)
    (2.7752463,1.940735328) (2.8000294,1.941226561) (2.8247765,1.941698512)
    (2.8500333,1.942161667) (2.8750613,1.942602780) (2.8998205,1.943022256)
    (2.9247960,1.943428934) (2.9498777,1.943821265) (2.9749720,1.944198223)
    (3.0000000,1.944559209) (3.0248960,1.944903971) (3.0499929,1.945237569)
    (3.0751819,1.945558813) (3.1000257,1.945862807) (3.1251558,1.946157793)
    (3.1501422,1.946439072) (3.1749316,1.946706722) (3.2000293,1.946966549)
    (3.2250507,1.947214833) (3.2499318,1.947451475) (3.2750809,1.947680674)
    (3.2999429,1.947897755) (3.3010300,1.947907037) (3.3248995,1.948106525)
    (3.3500541,1.948308045) (3.3749316,1.948498889) (3.4000196,1.948683167)
    (3.4250449,1.948859117) (3.4499410,1.949026671) (3.4749443,1.949187728)
    (3.4999619,1.949341923) (3.5250448,1.949489818) (3.5499836,1.949630478)
    (3.5749568,1.949765209) (3.5999922,1.949894376) (3.6250036,1.950017761)
    (3.6500160,1.950135728) (3.6750447,1.950248567) (3.6989700,1.950351763)
    (3.7000111,1.950356152) (3.7250127,1.950459119) (3.7499681,1.950557334)
    (3.7750276,1.950651564) (3.8000294,1.950741374) (3.8249715,1.950826962)
    (3.8499719,1.950908905) (3.8750034,1.950987256) (3.8999846,1.951061922)
    (3.9250025,1.951133318) (3.9500239,1.951201486) (3.9750180,1.951266486)
    (4.0000000,1.951328498) (4.0250190,1.951387770) (4.0499929,1.951444231)
    (4.0749992,1.951498176) (4.0999912,1.951549616) (4.1249930,1.951598709)
    (4.1499885,1.951645527) (4.1749897,1.951690194) (4.2000019,1.951732813)
    (4.2249990,1.951773431) (4.2500050,1.951812177) (4.2749887,1.951849087)
    (4.3000082,1.951884327) (4.3010300,1.951885730) (4.3250023,1.951917887)
    (4.3499959,1.951949877) (4.3750048,1.951980386) (4.4000023,1.952009451)
    (4.4249959,1.952037145) (4.4500026,1.952063549) (4.4750025,1.952088701)
    (4.5000031,1.952112665) (4.5250059,1.952135498) (4.5499959,1.952157237)
    (4.5750030,1.952177960) (4.6000031,1.952197692) (4.6250036,1.952216485)
    (4.6499965,1.952234378) (4.6749988,1.952251423) (4.6989700,1.952266999)
    (4.7000024,1.952267654) (4.7249964,1.952283103) (4.7499990,1.952297816)
    (4.7749984,1.952311822) (4.8000018,1.952325157) (4.8249975,1.952337846)
    (4.8500026,1.952349929) (4.8749976,1.952361425) (4.9000010,1.952372369)
    (4.9250025,1.952382784) (4.9499995,1.952392692) (4.9749996,1.952402122)
    (5.0000000,1.952411094)
    };
  \draw[black!80,line width=.75pt] plot[only marks,mark=*,mark size=1.96pt,
        mark options={solid,fill=white,draw=black}] coordinates {
    (1.6989700,1.892343559) (2.0000000,1.912296272) (2.4082400,1.930860176)
    (3.0000000,1.944559209) (4.0000000,1.951328498) (5.0000000,1.952411094)
    };
  \node[align=center,fill=white,inner sep=1pt] at (1.026,1.907) {Exact counts\\[1pt]\(N_k(3,1)^{1/k}\)};
  \node[align=center,fill=white,inner sep=1pt] at (2.99,1.860) {Overlap model\\[1pt]\(\widehat N_k^{1/k}\)};
  \draw[black!65,line width=.4pt] (2.905,1.8845) -- (2.65,1.933);
  \draw[black!65,line width=.4pt] (4.98,1.9478) -- (4.78,1.901);
  \node[left,inner sep=1.5pt] at (4.78,1.901) {\(1.952411\ldots\)};
\end{tikzpicture}
\endgroup
\caption{The filled points give the roots of the exact counts
through \(k=34\). The open circles mark selected model estimates.
The dashed line marks the common limit \(\rho\). At \(k=100\,000\)
the model gives \(1.952411\ldots\), while our bounds for the
actual root are \(1.93128\) and \(1.95253\).}
\label{fig:roots}
\end{figure}

\subsection{Odd multipliers at least five}

For \(a=5\), Theorem~\ref{thm:profile} at \(x=1/2\) gives
\(N_k(5,1)^{1/k}\to2\). This conclusion alone would still allow
\(N_k(5,1)/2^k\) to tend to zero. To bound the proportion from
below, it suffices to find a fixed positive fraction of the words
on which each residue has bounded multiplicity. The following
argument works for every odd \(a\ge5\).

By \eqref{eq:B}, the contribution of the \(j\)th one to
\(B_w/a^h\) is \(2^{i_j}/a^j\). This ratio decays geometrically
in \(i_j\) if the proportion of ones in the preceding word stays
above a number \(\beta>\log_a2\), apart from a bounded initial
deficit. Such a \(\beta\) can be chosen below \(1/2\) precisely
because \(a>4\).

Fix \(\log_a2<\beta<1/2\). Choose a word of length \(k\) uniformly
and let \(h_i\) be the number of ones in its first \(i\) positions.
There is an integer \(J\), independent of \(k\), for which at
least half the words satisfy
\begin{equation}\label{eq:prefix}
                  h_i\ge\beta i-J\qquad(0\le i\le k).
\end{equation}
Indeed, for \(0<t<1\) the expectation of \(t^{h_i}\) is
\(((1+t)/2)^i\). Markov's inequality gives
\[
 \Prob(h_i<\beta i-J)\le t^J R^i,\qquad
 R=t^{-\beta}(1+t)/2.
\]
At \(t=1\) the value of \(R\) is one and its derivative is
\(1/2-\beta>0\). Choose \(t<1\) close enough to one that \(R<1\)
and then \(J\) large enough that \(t^J\sum_{i\ge1}R^i<1/2\).

For the words satisfying \eqref{eq:prefix} one has
\(j-1=h_{i_j}\ge\beta i_j-J\). Therefore
\[
 0\le\frac{B_w}{a^h}
 \le a^{J-1}\sum_{i\ge0}(2a^{-\beta})^i=K_a<\infty .
\]
At fixed \(h\), two different words with the same residue give
distinct integers \(B_w\) differing by a multiple of \(a^h\).
Their ratios \(B_w/a^h\) are consequently separated by at least
one. At most \(1+\lfloor K_a\rfloor\) can lie in \([0,K_a]\).
Summing over \(h\) and using \eqref{eq:offset} gives
\[
 \frac{N_k(a,b)}{2^k}\ge\frac{1}{2b(1+\lfloor K_a\rfloor)}.
\]
This proportion is nonincreasing by \eqref{eq:update}, so it
has a positive limit.

For \(b=1\) the limit is strictly less than one. Write
\(p=\ord_a(2)\) for the least positive \(p\) with
\(2^p\equiv1\pmod a\). The words \(10^p\) and \(0^p1\) have
\(B_w=1\) and \(B_w=2^p\), respectively. By \eqref{eq:residue}
they give the same map. Thus the proportion is already below one
at \(k=p+1\).

\subsection{Multiplier one}

When \(a=1\), \(B_w\) is the integer whose binary digits in
increasing order of place value are the letters of \(w\).
It runs through \(0,\ldots,2^k-1\). Since \(0\le r<2^k\),
the integer \(C_r=(r+bB_w)/2^k\) equals
\(\lceil bB_w/2^k\rceil\). If \(b<2^k\), these ceilings visit
every integer from \(0\) to \(b\). Otherwise they are strictly
increasing. Hence
\[
 N_k(1,b)=\min(2^k,b+1).
\]
In particular, at \(b=1\) the all-even word gives \(z\) and every
other word gives \(z+1\). Retaining \(h_r\) would give \(k+1\)
pairs instead of two maps. This completes the proof of
Theorem~\ref{thm:main}.

\section{Equal maps and shortest representatives}\label{sec:collisions}

Fix \(a>1\) and \(b=1\). Two words \(w,w'\) of the same length
are called equivalent if they give the same affine map. Words of
different lengths are kept distinct. By \eqref{eq:residue} and
\eqref{eq:range}, equivalence holds exactly when
\begin{equation}\label{eq:collision}
 h(w)=h(w')=h,\qquad a^h\mid B_w-B_{w'} .
\end{equation}
The two integers \(B_w,B_{w'}\) are distinct for distinct words
by Lemma~\ref{lem:words}. The reduction modulo \(a^h\) accounts
for the collision. There is no ambiguity in the product of the
\(h\) generators representing the resulting map.

\subsection{Adding steps before and after a collision}

For two further words \(x,y\), equation~\eqref{eq:concat} gives
\[
 B_{xwy}-B_{xw'y}=2^{|x|}a^{h(y)}(B_w-B_{w'}).
\]
The slope of either longer word is \(a^{h(x)+h+h(y)}\). Cancelling
the common power of \(a\) shows that the longer words are equivalent
if and only if
\begin{equation}\label{eq:context}
                 a^{h+h(x)}\mid B_w-B_{w'}.
\end{equation}
Thus any common continuation preserves a collision. Placing a word
before the collision can separate the two maps. In Example~\ref{ex:three}
the difference for \(001\) and \(100\) is \(4-1=3\).
An initial one raises the required divisor to \(9\), so \(1001\)
and \(1100\) give different maps.

\begin{proposition}\label{prop:congruence}
Equivalence is a right congruence on parity words and is not
finitely generated as a right congruence.
\end{proposition}
\begin{proof}
Closure under appending the same word is the right congruence
property. To generate such a congruence from a list of pairs,
one can replace either member of a pair by the other at the
beginning of a word, leaving the rest unchanged, and repeat.

For \(h\ge1\) put \(p_h=\ord_{a^h}(2)\). The words
\(0^{p_h}1^h\) and \(1^h0^{p_h}\) are equivalent, since their
integers in \eqref{eq:B} differ by a factor of \(2^{p_h}\).
Their last bits differ. In any chain connecting them at least
one replacement must change the last bit and hence use the
whole word. Every intermediate word still contains \(h\) ones.
The generating list must therefore contain a pair with \(h\)
ones for every \(h\).
\end{proof}

\subsection{The minimum number of steps}

To find a representative of \(a^hz+d\), read the positions of
the ones from the end of the word. Let \(s_j=k-i_{h+1-j}\)
for \(1\le j\le h\), put \(s_0=0\) and write \(t_j=s_j-s_{j-1}\).
The gaps \(t_j\) are positive. Their sum \(s_h=k-i_1\) omits
exactly the zeroes preceding the first one. In this notation
\eqref{eq:residue} becomes
\begin{equation}\label{eq:gaps}
 d\equiv\sum_{j=1}^h a^{j-1}2^{-s_j}\pmod{a^h}.
\end{equation}
Conversely, any list of positive gaps with \(s_h\le k\) places
the ones at \(k-s_1,\ldots,k-s_h\).

Let \(c_h(d)\) be the smallest value of \(s_h\) giving \(d\)
in \eqref{eq:gaps}, with value \(+\infty\) if there is no such
list. Set \(c_0(0)=0\). For \(a=3\) this is the minimum inverse
cost \(A_h\) of Lean Assurance Lab~\cite[\S3]{lab}, which allows
the last inverse step to reach a multiple of three. If the first
gap is \(t\), multiplying by \(2^t\), subtracting one and dividing
by \(a\) gives the residue for the remaining gaps. Hence
\begin{equation}\label{eq:cost}
 c_h(d)=\min_{\substack{t\ge1\\2^td\equiv1\pmod a}}
 \left\{t+c_{h-1}\left(\frac{2^td-1}{a}\bmod a^{h-1}\right)\right\}.
\end{equation}
The minimum over an empty set is \(+\infty\). It suffices to
try \(t\le p_h\), since adding a full period gives the same
residue at the next stage and increases the length.

\begin{proposition}\label{prop:canonical}
The map \(a^hz+d\), \(0\le d<a^h\), occurs at length \(k\)
if and only if \(c_h(d)\le k\). Choosing the smallest minimizing
gap at each stage of \eqref{eq:cost} and placing \(k-c_h(d)\)
zeroes at the beginning gives a unique representative.
\end{proposition}
\begin{proof}
Every word gives a list of total length at most \(k\). Conversely,
the unused positions before the first one can be filled with
zeroes without changing any \(s_j\). In a shortest list the
remaining gaps after the first choice must be shortest for
their own residue. Induction on \(h\) therefore selects the
lexicographically first of all shortest lists, starting with
the empty list when \(h=0\).
\end{proof}

For example, at \(a=3\) one has \(c_5(227)=10\). The words
\(1011010001\) and \(1101100100\) both give \(243z+227\).
Their gaps are \((1,4,2,1,2)\) and \((3,3,1,2,1)\), respectively.
The rule selects the first word.

\subsection{The generating function for the classical map}

For \(a=3\) and \(h\ge1\), the possible constant terms over all
lengths are precisely the integers \(0\le d<3^h\) prime to three.
Indeed \eqref{eq:cost} excludes multiples of three. For every
other \(d\), two of \(t=1,2,3,4\) satisfy \(2^td\equiv1\pmod3\).
The corresponding powers of two differ by a factor of four, so
at most one gives \(2^td\equiv1\pmod9\). The other choice keeps
the next residue prime to three whenever \(h>1\). At \(h=1\)
either choice suffices. This proves \(c_h(d)\le4h\).

Put \(P_0(z)=1\) and
\(P_h(z)=\sum_{0\le d<3^h,\,3\nmid d}z^{c_h(d)}\) for \(h\ge1\).
A map first realized at length \(c\) contributes once at every
length \(k\ge c\), so Proposition~\ref{prop:canonical} gives
\begin{equation}\label{eq:series}
 F(z)=\sum_{k\ge0}N_k(3,1)z^k
       =\frac{1}{1-z}\sum_{h\ge0}P_h(z).
\end{equation}
Each coefficient is a finite sum since \(c_h(d)\ge h\). For
example \(P_1=z+z^2\) and \(P_2=z^2+2z^3+z^4+z^5+z^6\).

Theorem~\ref{thm:main} gives the radius \(1/\rho\) of \(F\).
To decide convergence on the boundary one needs more than the
exponential rate. A final segment with \(i\) ones fixes the
constant term modulo \(3^i\). Applying this restriction to a
suitable initial part of each word read backwards gives the
following estimate, proved in Appendix~\ref{app:walk}.

\begin{theorem}\label{thm:boundary}
Let \(L=\log(3\crit/(1-\crit))\) and
\(\nu=3\log3/(2L)=1.06861969\ldots\). Then
\[
 N_k(3,1)=O\bigl(\rho^k(k+1)^{-\nu}\bigr).
\]
In particular \(F\) converges absolutely on \(|z|=1/\rho\).
\end{theorem}

\begin{corollary}\label{cor:roots}
For \(h\ge1\) let \(\lambda_h>1\) be the unique solution of
\(P_h(1/\lambda_h)=1\). Then
\[
 \lambda_h<\rho,\qquad
 \lim_{h\to\infty}\lambda_h=\sup_{h\ge1}\lambda_h=\rho .
\]
\end{corollary}
\begin{proof}
Each \(P_h\) increases strictly from zero to \(2\cdot3^{h-1}\)
on \([0,1]\). To compare two such polynomials, concatenate a
chosen shortest list of \(h\) gaps with one of \(j\) gaps.
Reduction modulo \(3^h\) gives the first residue and hence
its chosen list. Subtract its sum in \eqref{eq:gaps} and multiply
the quotient after division by \(3^h\) by \(2^{s_h}\). This
recovers the second residue modulo \(3^j\). Distinct pairs thus
give distinct residues, and the shortest length for each result
is at most the sum of the two lengths. Consequently
\[
 P_{h+j}(x)\ge P_h(x)P_j(x)\qquad(0<x<1).
\]

By Theorem~\ref{thm:boundary} the sum in \eqref{eq:series} converges
at \(x=1/\rho\). If any \(P_h(x)\ge1\) there, then
\(P_{nh}(x)\ge1\) for every \(n\), a contradiction.
Conversely, fix \(1/\rho<x<1\). Some \(P_m(x)>1\), since
otherwise \(1/\rho<y<x\) would give
\(P_h(y)\le(y/x)^hP_h(x)\le(y/x)^h\) and \(F(y)\) would converge.
Writing \(h=nm+r\) with \(0\le r<m\) gives
\(P_h(x)\ge P_m(x)^nP_r(x)>1\) for all large \(h\).
Thus \(\lambda_h>1/x\) eventually. Letting \(x\) decrease to
\(1/\rho\) proves the assertion.
\end{proof}

\subsection{Selection by a finite automaton}

\begin{proposition}\label{prop:noauto}
The series \(F\) is not rational. For each odd \(a>1\), no
regular language of parity words contains exactly one representative
of each map at each length.
\end{proposition}
\begin{proof}
By Theorem~\ref{thm:boundary}, \(F\) is bounded on its closed
disk of convergence. A rational function of finite Taylor radius
has a pole on the boundary. For \(a=3\) a regular choice of
representatives would give \(F(z)=u(I-zM)^{-1}v\), where \(M\)
counts the transitions of a deterministic finite automaton and
\(u,v\) specify its initial and accepting states. This contradicts
the first assertion.

For \(a\ge5\) suppose a deterministic finite automaton accepts
at most one word for each map at each length. Call a state useful
if some continuation leads to acceptance. Suppose a word \(w\)
reaches a state from which every continuation remains useful.
Put \(r=h(w)\). At stage \(j=1,\ldots,n\), append either
\(10^{p_{r+j}}\) or \(0^{p_{r+j}}1\). There are \(r+j-1\)
preceding ones, so \eqref{eq:context} makes the two choices
equivalent even in the presence of all the preceding blocks.
For \(n\) sufficiently large, two of the \(2^n\) equivalent
words reach the same useful state. A common accepting continuation
then contradicts uniqueness.

From every reachable useful state some word must therefore lead
to a state from which acceptance is impossible. There are only
finitely many states, so these words can all be extended to
one length \(m\). At most \(2^m-1\) of the blocks of length
\(m\) can preserve usefulness from any one state. Splitting
a word into such blocks and a remainder gives at most
\(2^m(2^m-1)^{\lfloor k/m\rfloor}=o(2^k)\) accepted words of
length \(k\). By Theorem~\ref{thm:main} this is too few for a
complete selection.
\end{proof}

\section{Counting entropy}\label{sec:info}

For the classical map, give each of the \(N_k=N_k(3,1)\) maps
equal weight. The mean number of parity words representing one
map is \(2^k/N_k\). Taking logarithms relates this mean to the
counting entropy \(S_k=\log N_k\) by
\[
 \frac{1}{k}\log\frac{2^k}{N_k}=\log2-\frac{S_k}{k}.
\]
Theorem~\ref{thm:main} therefore gives
\[
 s=\lim_{k\to\infty}\frac{S_k}{k}=\log\rho,\qquad
 \Delta s=\log2-\log\rho=0.0239936766\ldots .
\]
For \(a\ge5\) and \(b=1\), the mean number of words per map
tends to \(1/\kappa_a\). In this case collisions still occur,
but their contribution to the logarithm of the mean per step
tends to zero.

Sampling the words uniformly gives a different distribution on
maps. At \(k=3\) the map \(3z+2\) then has probability \(2/8\)
and each of the other six maps has probability \(1/8\). The
counting entropy is \(\log7\), whereas the Shannon entropy of
this distribution is \(\log8-\frac14\log2\). In general the latter
depends on the multiplicity of each map.

\section{Open questions and verification}\label{sec:open}

The exponential rate leaves the order of \(N_k(3,1)/\rho^k\)
undetermined. The proof of Theorem~\ref{thm:boundary} singles
out the range
\[
 h=\crit k-\frac{3}{2L}\log(k+1)+O(1).
\]
If for each large \(k\) some \(h\) in this range gives a fixed
positive fraction of the \(3^h\) possible constant terms, then
the upper bound in that theorem has the correct order. For
\(a\ge5\) the corresponding quantitative problem is to determine
\(\kappa_a\), or to bound the difference between \(N_k(a,1)/2^k\)
and its limit. Whether \eqref{eq:profile} holds for every \(x\)
when \(a\) has several distinct prime factors also remains open.

Proposition~\ref{prop:noauto} excludes a regular choice of
representatives but gives no quantitative lower bound on the
memory required to make the choice up to a given length.
A further question concerns the distribution of the number of
words per map. Estimates for its large values would help determine
the R\'enyi entropy rates of order greater than one and the lower
order terms in the Shannon entropy.

Appendix~\ref{app:checks} gives the finite counts and the
numerical bounds on the constants. These calculations use all
residue classes at each length. Restricting the starting values
to a prescribed set can remove some classes altogether. The
unrestricted counts give no criterion for convergence of an
individual Collatz orbit.

\paragraph{AI assistance.} Generative AI helped develop the mathematical arguments and verification programs and drafted most of the text.

\clearpage
\appendix

\section{Distinct residues of block sums}\label{app:block}

In \eqref{eq:block} each additional block multiplies the remaining
sum by the same rational number \(q/s\). Reduction modulo \(q^n\)
can identify distinct sums, although a sufficiently high power of
\(q\) distinguishes all of them. The proof below compares the
information in the first \(n\) digits with that in the additional
digits. It adapts the argument of Leen~\cite[\S6]{leen} to blocks
with fixed length and a fixed number of ones.

\begin{lemma}\label{lem:separation}
Let \(q\ge2\) be a prime power, \(s\) a positive integer coprime to \(q\), and \(D\) a nonempty finite set of integers. Suppose for every \(n\) the sums
\[
 P=\sum_{i=0}^{n-1}(q/s)^i d_i,\qquad d_i\in D,
\]
are all distinct as rationals. If \(R_n\) counts their residues modulo \(q^n\), then
\[
 \lim_{n\to\infty}\frac{\log R_n}{n}=\min\{\log |D|,\log q\}.
\]
\end{lemma}

\begin{proof}
For a rational number \(V\) whose denominator is prime to \(q\),
write \([V]_j\) for its least nonnegative residue modulo \(q^j\).
Write \(V_j\) for the digit at position \(j\), so that
\([V]_{j+1}=[V]_j+q^jV_j\). Positions start at zero.
For a finite random variable \(V\) with probabilities \(p_v\)
write \(\Ent(V)=-\sum_v p_v\log p_v\). Conditional entropy is
the average of the entropies of the conditional distributions.

Choose the \(d_i\) independently and uniformly from \(D\).
Define \(Y=\sum_{i\ge0}(q/s)^id_i\) by its residues. Only the
first \(j\) terms enter \([Y]_j\). Put
\[
 E_j=\Ent([Y]_j),\qquad e_j=E_{j+1}-E_j
     =\Ent(Y_j\mid[Y]_j).
\]
Since \(Y=d_0+(q/s)Y'\) with \(Y'\) an independent copy of
\(Y\), fixing \(d_0\) makes \([Y]_{j+1}\) and \([Y']_j\)
determine one another. The same holds one digit further.
Conditioning on \(d_0\) therefore gives
\[
 e_{j+1}\ge\Ent(Y_{j+1}\mid[Y]_{j+1},d_0)=e_j .
\]
The increments are bounded by \(\log q\), so \(E_n/n\) tends
to \(\ell=\lim_j e_j\). Since
\[
 E_n\le\log R_n\le n\min\{\log |D|,\log q\},
\]
it remains to rule out \(\ell<\log |D|\) and \(\ell<\log q\)
holding simultaneously. Suppose both inequalities hold.

\paragraph{Recovering the first \(n\) choices.}
Take \(P\) to be the sum of the first \(n\) terms. The integers
\(s^{n-1}P\) have absolute value at most
\(n\max_{d\in D}|d|\max(q,s)^{n-1}\). Choose an integer \(C\ge1\)
such that \(q^{(1+C)n}\) exceeds twice this bound for all \(n\).
With \(T=Cn\), the residue \([P]_{n+T}\) then determines the
integer \(s^{n-1}P\) and hence all \(n\) choices by hypothesis.

Separate the low \(n\) digits of \(P\) from its remaining digits.
With \(Y''\) the independent copy of \(Y\) formed from
\(d_n,d_{n+1},\ldots\), put
\[
 U=[P]_n=[Y]_n,\qquad X=(P-U)/q^n,\qquad Z=s^{-n}Y'' .
\]
Then \(Y=U+q^n(X+Z)\). The pair \((U,[X]_T)\) determines
\([P]_{n+T}\), so the chain rule gives
\begin{equation}\label{eq:extra}
 \Ent([X]_T\mid U)=n\log|D|-E_n .
\end{equation}
This is at least a positive multiple of \(T\) since
\(\ell<\log|D|\). On the other hand, multiplication by \(s^{-n}\)
permutes the residues at every precision, so
\(\Ent([Z]_T)=E_T\). It follows that
\begin{equation}\label{eq:small}
 \Ent([X+Z]_T\mid U)-\Ent([Z]_T)
      =E_{n+T}-E_n-E_T=o(T).
\end{equation}
Thus adding the remaining digits of \(P\) to \(Z\) would
increase the entropy by only \(o(T)\). The next two steps give
a lower bound proportional to \(T\).

\paragraph{Addition of two consecutive digits.}
For independent \(A,B\) in \(G=\Z/q^2\Z\) the distribution
of \(A+B\) is a mixture of translates of the distribution of
\(B\). Concavity gives \(\Ent(A+B)\ge\Ent(B)\).
For fixed \(\epsilon,\delta>0\) the difference is bounded below
by a positive constant whenever
\begin{equation}\label{eq:gain}
 \Ent([A]_1)\ge\epsilon,\qquad
 \Ent(B)-\Ent([B]_1)\le\log q-\delta .
\end{equation}

Indeed equality would force all translates with positive weight
to agree by strict concavity. The first inequality supplies two
values of \(A\) of positive probability that differ modulo \(q\).
Write \(q=p^m\). Their difference has \(p\)-adic valuation less
than \(m\), so the subgroup it generates contains \(qG\).
Invariance under \(qG\) would make the high digit of \(B\)
uniform conditional on its low digit. This contradicts the
second inequality. The lower bound is uniform by continuity
on the compact set of pairs of distributions satisfying
\eqref{eq:gain}.

\paragraph{Summing over disjoint pairs of digits.}
For \(0\le i\le T-2\), consider the two digits of \(X\) at
\(i,i+1\) conditional on \(U,[X]_i\) and those of \(Z\)
conditional on \([Z]_i\). Call the resulting variables \(A,B\)
and write \(a_i,b_i\) for the two quantities on the left of
\eqref{eq:gain}. They depend on the conditioning values. Since
\((U,X)\) and \(Z\) are independent, \(a_i\) and \(b_i\) are
independent. The chain rule and \eqref{eq:extra} give
\[
 \sum_{i=0}^{T-2}\E a_i\ge n\log |D|-E_n-\log q,\qquad
 \E b_i=e_{i+1}\le\ell .
\]
The subtracted \(\log q\) bounds the contribution of the one
unpaired final position in the first sum. Since \(0\le a_i\le\log q\),
one can choose \(\epsilon>0\) small enough that
\(\sum_i\Prob(a_i\ge\epsilon)\gg T\). For
\(\delta=(\log q-\ell)/2\), Markov's inequality gives
\[
 \Prob(b_i\le\log q-\delta)\ge1-\ell/(\log q-\delta)>0
\]
uniformly in \(i\). By independence the sum of the expected
increases in entropy over all pairs is \(\gg T\).

Choose in advance the even or the odd starting positions,
whichever gives at least half this expected increase. The
chosen pairs are disjoint. Partition the \(T\) digits into
these pairs and the remaining single digits. In the chain rule
for the sum given \(U\), condition each part further on both
input residues up to its starting position. These determine
the preceding output and the incoming carry. The extra
conditioning can only lower the entropy on average, and
the fixed carry translates the sum without changing its entropy.
Each pair therefore contributes at least the corresponding
conditional entropy from \(Z\) plus the expected increase for
the pair. Each single digit contributes at least its conditional
entropy from \(Z\). Summing gives a lower bound \(\gg T\)
for the left side of \eqref{eq:small}, a contradiction.
\end{proof}

\section{Convergence at the growth radius}\label{app:walk}

The proof of Theorem~\ref{thm:boundary} uses the order of the
last few odd steps to restrict the possible residues. It follows
the first crossing argument for inverse paths in Lyapunov
Weaver~\cite[Theorem 3 and \S6]{weaver}, using the binary
parities in reverse order.

\subsection{A cover by final segments}

Fix \(h\) and let \(w=xy\) be a word of length \(k\) containing
\(h\) ones. If the last \(j\) letters form the word \(y\) with
\(i\) ones, then \eqref{eq:concat} gives
\[
               B_w\equiv2^{k-j}B_y\pmod{3^i}.
\]
Specifying \(y\) therefore leaves at most \(3^{h-i}\) possible
residues modulo \(3^h\). Different final segments may give
overlapping sets of residues. For an upper bound it suffices
to cover all the words and add these estimates.

Read the word from right to left and give the bits independently
probability \(\crit\) of being one, without conditioning on their
total number. Let \(I_j\) be the number of ones read in \(j\)
steps and write
\[
 Y_j=L(I_j-\crit j),\qquad L=\log\frac{3\crit}{1-\crit}.
\]
The equation \(H(\crit)=\crit\log3\) gives
\(\crit L=-\log(1-\crit)\). Hence the probability of a specified
prefix of the reversed word with \(i\) ones is
\begin{equation}\label{eq:change}
             \crit^i(1-\crit)^{j-i}=3^{-i}\exp(Y_j).
\end{equation}
This identity relates the fraction \(3^{-i}\) of residues that
the prefix can cover to the probability of seeing that prefix.

For fixed \(k,h\) put
\[
 v=\tfrac32\log(k+1)+L(h-\crit k),\qquad
 g(j)=v+\tfrac32\log\frac{k-j+1}{k+1}.
\]
Let \(\tau\) be the first \(1\le j\le k\) with \(Y_j\ge g(j)\),
or \(\infty\) if there is no crossing. The walk starts at zero.
When \(v>0\), every word with \(h\) ones starts below the
boundary and reaches it by time \(k\), since \(Y_k=g(k)\).

\begin{lemma}\label{lem:cross}
For \(v>0\) and \(1\le j\le k\),
\[
 \Prob(\tau=j)\le C(1+v)(j+1)^{-3/2},
\]
where \(C\) is independent of \(v,j,k\).
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:boundary} from Lemma~\ref{lem:cross}]
For a prefix \(p\) giving a first crossing at \(j\), its fraction
of possible residues is at most
\(3^{-i}=\Prob(p)e^{-Y_j}\le\Prob(p)e^{-g(j)}\)
by \eqref{eq:change}. The events specifying first crossing
prefixes are disjoint even when their residue sets overlap.
Summing over the prefixes, including those that cannot be
completed to a word with \(h\) ones, gives for \(v>0\)
\begin{align*}
 3^{-h}M_{k,h}(3)
 &\le\sum_{j=1}^k e^{-g(j)}\Prob(\tau=j)\\
 &\le C(1+v)e^{-v}
 \sum_{j=1}^k
 \left(\frac{k+1}{(k-j+1)(j+1)}\right)^{3/2}.
\end{align*}
The sum is bounded independently of \(k\), as follows by
splitting at \(k/2\) and comparing each half with
\(\sum_{j\ge1}j^{-3/2}\). For \(v\le0\) the bound
\(3^{-h}M_{k,h}(3)\le1\) suffices.

Put \(u=\log3/L\), so \(\nu=3u/2\). Solving for \(h\) in the
definition of \(v\) gives
\[
 3^h=\rho^k(k+1)^{-\nu}e^{uv}.
\]
As \(h\) increases by one, \(v\) increases by \(L\). Since
\(\crit>1/2\), one has \(0<u<1\). Summing \eqref{eq:layer}
over this progression gives
\[
 \frac{N_k(3,1)}{\rho^k(k+1)^{-\nu}}
 \ll \sum_{v\le0}e^{uv}+\sum_{v>0}(1+v)e^{-(1-u)v}=O(1).
\]
Finally \(H(\crit)<\log2\), so
\[
 \crit<\log_3 2<12/19<\frac{\sqrt3}{1+\sqrt3}.
\]
The last two inequalities follow from \(2^{19}<3^{12}\) and
\(12^2<3\cdot7^2\). Thus \(L<\frac32\log3\) and \(\nu>1\),
which proves convergence on the circle.
\end{proof}

\subsection{The probability of a first crossing}

The power \(3/2\) in Lemma~\ref{lem:cross} comes from splitting
the first \(j\) steps into three independent parts. Before the
crossing the first part must stay below a fixed level. Read
backwards from the crossing, the last part must stay above a
logarithmic boundary. Once these two parts are fixed, the sum
of the middle part must lie in an interval of bounded length.
Each restriction supplies a factor of order at most \(j^{-1/2}\)
for fixed \(v\).

\begin{proof}[Proof of Lemma~\ref{lem:cross}]
Take \(S=Y\) or \(S=-Y\), starting at zero, with increment bound \(D\) and variance \(\sigma^2>0\) per step. For any \(b\ge0\),
\begin{equation}\label{eq:flat}
 \Prob\{\min_{1\le i\le n} S_i\ge-b\}\ll (1+b)n^{-1/2}.
\end{equation}
To see this, stop upon exiting \((-b-1,\sqrt n)\), at time \(\zeta\). For \(W=S_{\zeta\wedge m}\) optional stopping for the martingales \(S_i\) and \(S_i^2-i\sigma^2\) gives \(\E W=0\) and \(\E W^2=\sigma^2\E(\zeta\wedge m)\). Since \(-A\le W\le B\) with \(A=b+1+D\), \(B=\sqrt n+D\), the inequality \((W+A)(B-W)\ge0\) gives \(\E W^2\le AB\). Letting \(m\to\infty\) shows \(\E\zeta\le AB/\sigma^2\) and \(\E S_\zeta=0\). Since \(S_\zeta\ge\sqrt n\) on an upper exit and \(S_\zeta\ge-A\) otherwise, the probability of an upper exit is at most \(A/(\sqrt n+A)\). Adding \(\Prob(\zeta>n)\le\E\zeta/n\) proves \eqref{eq:flat}.

Now set \(f(i)=\frac32\log(i+1)\), \(\eta=\inf\{i\ge1:S_i\le-f(i)\}\) and \(p_n=\Prob(\eta>n)\). The flat estimate with \(b=f(n)\) gives \(p_n\ll(1+\log(n+1))/\sqrt n\). At the first crossing \(S_\eta\ge-f(\eta)-D\). Stopping at \(\eta\wedge m\) gives
\[
 \E[S_m\mathbf1_{\{\eta>m\}}]
 \le D+\E f(\eta\wedge m)
 =D+\sum_{i=0}^{m-1}(f(i+1)-f(i))p_i=O(1),
\]
where the preliminary estimate makes the last sum bounded. For \(m=\lfloor n/2\rfloor\), condition on survival and the position at \(m\). Survival to \(n\) requires staying above \(-f(n)\) on the second part. Applying \eqref{eq:flat} to its independent increments yields
\[
 p_n\ll n^{-1/2}\left((1+f(n))p_m+\E[S_m\mathbf1_{\{\eta>m\}}]\right)
      \ll n^{-1/2}.
\]

On \(\{\tau=j\}\), the value \(Y_j\) lies between \(g(j)\) and \(g(j)+D+\frac32\log2\). Divide the \(j\) steps into three consecutive blocks of lengths at least \(j/4\) for \(j\ge6\). The first block must stay below \(v\), an event of probability \(O((1+v)/\sqrt j)\) by \eqref{eq:flat} applied to \(-Y\). In the final block read the increments backwards. For every distance \(r\) inside this block,
\[
 Y_j-Y_{j-r}>g(j)-g(j-r)
       =-\tfrac32\log\left(1+\frac{r}{k-j+1}\right)\ge-f(r).
\]
The final block therefore has probability \(O(j^{-1/2})\) of meeting the required restriction. These two conditions concern disjoint blocks. Given both blocks, the middle sum must fall in a fixed-length interval. It is a translated and scaled binomial variable with fixed success probability, whose largest atom is \(O(j^{-1/2})\) by Stirling's formula. Multiplication proves the bound, increasing the constant for \(j<6\).
\end{proof}

\section{Finite calculations}\label{app:checks}

The counts below were computed in two ways. The first calculation
iterates each \(r=0,\ldots,2^k-1\) and records its slope and
constant term. The second starts at \([1,0]\) and applies
\eqref{eq:update} for both choices of \(e\), retaining one copy
of each pair after every step. The sets of pairs agree.
\begin{center}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Depth \(k\)&3&5&8&10&12&14&16\\
\midrule
Histories \(2^k\)&8&32&256&1\,024&4\,096&16\,384&65\,536\\
\(N_k(3,1)\)&7&21&127&438&1\,535&5\,425&19\,275\\
\(N_k(5,1)\)&8&31&237&924&3\,613&14\,172&55\,727\\
\(N_k(7,1)\)&8&29&216&844&3\,327&13\,182&52\,375\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Counts through 34 steps}

For Figure~\ref{fig:roots}, let \(R_{k,h}\) be the set of residues
of \(B_w\) modulo \(3^h\) for words of length \(k\) with \(h\)
ones. Its cardinality is \(M_{k,h}(3)\). Appending a zero or a
one gives, for \(1\le h\le k+1\),
\[
 R_{k+1,h}=R_{k,h}\cup
 \{(3r+2^k)\bmod 3^h:r\in R_{k,h-1}\},
\]
where \(R_{k,0}=\{0\}\) and \(R_{k,h}\) is empty for \(h>k\).
Since a final zero leaves \(B_w\) unchanged, a residue first
seen at length \(s\) contributes once to each count from \(s\)
onwards at the same \(h\).

To reduce the storage required for larger \(h\), fix the positions
\(i_1<\cdots<i_t\) of the last \(t\) ones. If \(u\) is the prefix
of length \(i_1\), then \eqref{eq:B} gives
\[
 B_w=3^tB_u+D,\qquad D=\sum_{j=1}^t2^{i_j}3^{t-j}.
\]
Different values of \(D\bmod3^t\) give disjoint sets of residues.
Within each such group it suffices to take the union of the
translates of \(R_{i_1,h-t}\) by \(\lfloor D/3^t\rfloor\)
modulo \(3^{h-t}\). Processing the position lists in order of
\(i_t\) gives the first length \(i_t+1\) at which each new
residue occurs. For \(h<t\) the recurrence above suffices.

The calculations with \(t=6\) and \(t=7\) agree through \(k=34\).
The counts through \(k=20\) agree with Said Duran~\cite[\S4]{duran}.
The last two counts are \(N_{33}=1\,078\,910\,229\) and
\(N_{34}=2\,064\,836\,489\). The table gives the intervening values.
\begin{center}
\begin{tabular}{@{}rr@{\qquad}rr@{\qquad}rr@{}}
\toprule
\(k\)&\(N_k(3,1)\)&\(k\)&\(N_k(3,1)\)&\(k\)&\(N_k(3,1)\)\\
\midrule
21&468\,345&25&6\,116\,464&29&80\,843\,162\\
22&889\,180&26&11\,650\,326&30&154\,390\,110\\
23&1\,689\,686&27&22\,207\,183&31&295\,010\,311\\
24&3\,213\,595&28&42\,356\,936&32&564\,030\,162\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Minimum lengths and numerical bounds}

For the minimum lengths at \(a=3\), put
\[
 E(y)=
 \begin{cases}
 c_{h-1}((y-1)/3)&y\equiv1\pmod3,\\
 +\infty&\text{otherwise}.
 \end{cases}
\]
Taking a gap of one or continuing for another step in
\eqref{eq:cost} gives
\[
 c_h(d)=1+\min\{E(2d),c_h(2d)\},
\]
where \(2d\) is reduced modulo \(3^h\). Doubling permutes the
units. On each cycle a minimum is reached within one full turn,
since another turn repeats the same choices at greater cost.
Starting with infinite lengths and visiting the cycle twice in
reverse order therefore suffices. The result can also be checked
by testing the displayed recurrence at every unit.

There are \(3\,188\,646\) units modulo \(3^{14}\). The largest
minimum length is \(33\), attained three times. Substituting
the two rational endpoints into \(P_{14}(1/x)-1\) and clearing
denominators gives
\[
              1.844000946<\lambda_{14}<1.844000947 .
\]
The representatives selected by Proposition~\ref{prop:canonical}
were compared with all parity words through length ten for
\(a=3,5,7,9,15\).

To check \eqref{eq:decimal}, put \(t=(x-1)/(x+1)\) for \(x>0\).
The logarithm satisfies
\[
 \left|\log x-2\sum_{j=0}^{m-1}\frac{t^{2j+1}}{2j+1}\right|
 \le\frac{2|t|^{2m+1}}{(2m+1)(1-t^2)} .
\]
Using \(m=48\) and rational arithmetic, the function
\(H(x)-x\log3\) is positive at \(0.6090897679238186\) and
negative at \(0.6090897679238187\). Multiplying the resulting
bounds on \(\crit\) by bounds on \(\log3\) and comparing with
the logarithms of the two proposed endpoints gives the interval
for \(\rho\).

\clearpage
\section{An overlap model for long parity sequences}\label{app:overlap}

\subsection{The two contributions to a constant term}

For \(h\ge1\) the constant terms of slope \(3^h\) lie among the
units modulo \(3^h\), by \eqref{eq:residue}. Appending a zero to
a word of length \(k\) sends its constant term \(d\) to \(d/2\).
Appending a one sends it to \((3d+1)/2\). Here the fractions are
read modulo the new slope. Both operations are injective within
a fixed slope. The difficulty in counting their union is to
determine the size of the intersection.

We group the output constants by their last two ternary digits.
This distinguishes the two possible classes of the odd branch
modulo \(9\), since \(3d+1\) depends only on \(d\bmod3\).
For \(h\ge2\) put \(Y=\{1,2,4,5,7,8\}\) and let \(X_{k,h,y}\)
count the distinct constants congruent to \(y\bmod9\).
Each class has room for \(C_h=3^{h-2}\) constants. For \(h\ge3\)
the two contributions to class \(y\) at length \(k+1\) have sizes
\[
 A=X_{k,h,\,2y\bmod9},\qquad
 B=\sum_{\substack{z\in Y\\3z+1\equiv2y\pmod9}}X_{k,h-1,z}.
\]
For example, \(y=2\) receives the even branch from class \(4\)
and the odd branch from classes \(1,4,7\).

Two independent uniform subsets of sizes \(A,B\) in a set of
size \(C_h\) have expected intersection \(AB/C_h\).
Using this expression for the overlap defines a numerical model.
An upper bound follows by ignoring the overlap and respecting the
size of each class. The respective updates are
\begin{equation}\label{eq:overlap}
 \Phi(A,B)=A+B-AB/C_h,\qquad
 \Psi(A,B)=\min\{C_h,A+B\}.
\end{equation}
Each update uses its own previous counts. We start at length zero,
keep the exact counts for \(h\le2\) and take zero for \(h>k\).
At \(h=2\) the six constants in the order listed in \(Y\) first
appear at lengths \(4,3,3,5,6,2\), respectively. Each remains
available at every greater length by Proposition~\ref{prop:canonical}.
Summing over slopes and classes gives \(\widehat N_k\) for \(\Phi\)
and \(U_k\) for \(\Psi\).

\subsection{The limit of the model}

The intersection estimate requires no fitted parameters. The actual sets need not intersect as independent random sets would.
The model nevertheless gives the correct growth constant.

\begin{proposition}\label{prop:overlap}
For every \(k\ge0\),
\[
 N_k(3,1)\le U_k,\qquad
 \frac{3}{k+3}U_k\le\widehat N_k\le U_k .
\]
Consequently both \(U_k^{1/k}\) and \(\widehat N_k^{1/k}\) tend to
\(\rho\).
\end{proposition}
\begin{proof}
Both updates are nondecreasing on \([0,C_h]^2\), and
\(\Phi\le\Psi\) there. The second update bounds the size of any
union of the indicated sizes. This proves both upper bounds by
induction. For \(0\le r\le1\),
\[
 \Phi(rA,rB)\ge r(1-r/4)\Psi(A,B).
\]
Indeed if \(A+B\le C_h\), use \(AB\le (A+B)^2/4\).
Otherwise decrease the two arguments until their sum is \(C_h\)
and apply monotonicity. Starting with equal counts and using
\(r=3/(k+3)\), one has \(r(1-r/4)\ge3/(k+4)\).
Induction in each class proves the lower bound on the model.

Summing the upper update at fixed \(h\) gives at most the sum
of the preceding two counts at \(h\) and \(h-1\), since each
input class contributes once to each branch. The count is also
at most \(3^h\). Hence
\[
 N_k(3,1)\le U_k\le
 \sum_{h=0}^k\min\left\{\binom{k}{h},3^h\right\}
 \le (k+1)\rho^k.
\]
Taking \(k\)th roots and applying Theorem~\ref{thm:main} gives
both limits.
\end{proof}

\subsection{Numerical checks and the last point of the graph}

The maximum of \(\bigl|\widehat N_k^{1/k}-N_k(3,1)^{1/k}\bigr|\)
is less than \(0.009\) for \(1\le k\le34\) and
less than \(0.000065\) for \(20\le k\le34\). These comparisons
give no error bound for larger \(k\). The entries in the second
row below are numerical evaluations of the model.
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
\(k\)&34&100&1\,000&10\,000&100\,000\\
\midrule
\(\widehat N_k^{1/k}\)&1.879240&1.912296&1.944559&1.951328&1.952411\\
\bottomrule
\end{tabular}
\end{center}

To evaluate \eqref{eq:overlap} we multiply counts and capacities
by \(p^h(1-p)^{k-h}\) to keep their sizes manageable. The two
incoming scaled counts then acquire factors \(1-p\) and \(p\).
We use \(p=0.61\), replacing classes whose scaled capacity falls
below \((3p/(1-p))^{-64}\) by full classes, and setting the counts
above \(\lceil pk+5\sqrt{k}\rceil\) to zero. Repeating with
\(p=0.6095\), exponent \(-96\) and width \(7\sqrt{k}\) changes the
reported roots by less than \(10^{-10}\). The unscaled recursion
without truncation gives the same six decimal places through
\(k=512\).

For comparison, direct inequalities for the actual count give
\[
 1.93128<N_{100\,000}(3,1)^{1/100\,000}<1.95253 .
\]
To see this, put \(k=100\,000\), \(h=63\,093=\lceil k\log_3 2\rceil\).
At least \(\binom{k}{h}/k\) words with \(h\) ones have at least
\(jh/k\) ones in every prefix of length \(j\). Indeed, rotate each
word just after a minimum of the prefix count minus \(jh/k\).
Each rotated word has at most \(k\) preimages. On these words the
position \(i_j\) of the \(j\)th one satisfies \(i_j\le(j-1)k/h\).
Thus \(0<B_w/3^h=\sum_j2^{i_j}/3^j\le h/3\). By Lemma~\ref{lem:words}
the integers \(B_w\) are distinct, so one residue accounts for at
most \(\lceil h/3\rceil\) of them.

For the upper bound take \(m=60\,905\). The layers through \(m\)
contain at most \(1+\sum_{i=1}^m2\cdot3^{i-1}=3^m\) maps. In the
remaining binomial sum the ratio of successive terms is at most
\((k-m-1)/(m+2)\). The two estimates give
\[
 \frac{\binom{k}{h}}{k\lceil h/3\rceil}\le N_k(3,1)
 \le 3^m+\frac{m+2}{2m+3-k}\binom{k}{m+1}.
\]
Comparing the outer terms with the \(k\)th powers of the stated
decimal endpoints uses only integer arithmetic.

\end{document}